\PassOptionsToPackage{hypertexnames=false}{hyperref}
\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,booktabs}
\newtheorem{proposition}{Proposition}
\usepackage{tikz,pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.18}
\usepackage[labelfont=bf,labelsep=space]{caption}
\usepackage{xurl}
\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}
\title{Integral-time bounds for a two-coordinate diffusion from a scalar Poisson problem}
\author{Rongzhen Dai\\Independent Researcher, Yangzhou, China\\[3pt]\small Corresponding author: \href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}\\\small ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
An equilibrium reduction can preserve an observed coordinate's distribution while changing the time over which its fluctuations persist. We study this discrepancy for a reversible two-coordinate diffusion with a fixed-stiffness harmonic interaction whose conditional center is linear in the observed coordinate. Under regularity, curvature and Poincar\'e assumptions on the observed potential and marginal, one scalar Poisson solve gives two-sided bounds on the integrated correlation time at every positive hidden mobility. With nonzero coupling, the upper endpoint is attained precisely for quadratic observed potentials. With nonzero coupling and a nonquadratic potential, adding the centered hidden coordinate to the trial space improves the lower endpoint and gives a finite relative error guarantee in the slow-mobility limit. A nonpolynomial example admits an exact scalar solution and a separate two-dimensional numerical comparison. Along a quartic path at fixed temperature and hidden mobility, the evaluated relative error bound increases from \mbox{\(7.15\%\)} at the shallowest barrier studied to \mbox{\(95.68\%\)} at the highest. The interval gives a computable bound on the relative overestimate of the full time when the friction-corrected scalar time is used.
\end{abstract}


\section{Introduction}
A one-dimensional equilibrium reduction can reproduce the observed histogram of a coupled diffusion and still give an inaccurate time scale. This matters when integrated correlation time is used to choose an averaging duration or assess the precision of a time average. We ask how much one scalar Poisson solution tells us about that time in the original dynamics, even when the hidden coordinate has a mobility very different from that of the observed coordinate.

Conditional-expectation coarse graining preserves equilibrium statistics \citep{r16}. The coordinate--Gaussian-bath model and its scalar fast-bath limit have also been studied, with finite-order reductions in the harmonic case \citep{r17}. For constant coupling stiffness and a linear conditional center, the effective friction correction in Eq.~(4.3) of \citet{berezhkovskii_slow2011} yields the reduced friction factor \(1+h^2/\nu\) after conversion to our units. Here \(h\) is the slope of the conditional equilibrium mean of the hidden coordinate, and \(\nu\) is its mobility relative to the unit mobility of the observed coordinate. The Dirichlet variational principle expresses the asymptotic variance of a centered observable \citep{huang_variational}. \citet{berezhkovskii_aniso} used an additional hidden-coordinate trial function to estimate reaction rates.

Our observable is the stationary integrated correlation time of the observed coordinate. The known friction correction gives an estimate from the scalar time. We prove that this estimate bounds the full time from above at every positive hidden mobility, characterize when it is exact, and obtain a lower bound from the same scalar solution. For nonzero coupling and nonquadratic potentials, adding the centered hidden coordinate keeps the relative interval width finite as the hidden mobility tends to zero. The interval width divided by the lower endpoint bounds the friction-corrected estimate's relative overestimate of the full time. The numerical examples evaluate that bound along a quartic barrier path.

\section{Model and quantities}
Let \(q\) be the observed coordinate, \(y\) the hidden coordinate, and
\(V(q,y)=W(q)+\tfrac{\kappa}{2}(y-hq)^2\). We consider the reversible diffusion
\begin{equation}
 dq=-V_q\,dt+\sqrt{2T}\,dB^{(q)},\qquad
 dy=-\nu V_y\,dt+\sqrt{2\nu T}\,dB^{(y)}
 \label{eq:sde}
\end{equation}
on \(\mathbb R^2\), where \(T,\kappa,\nu>0\), \(h\in\mathbb R\), and \(B^{(q)},B^{(y)}\) are independent Brownian motions. We assume \(W\in C^2(\mathbb R)\), \(W''\) is bounded below, and \(\rho(dq)=Z^{-1}e^{-W(q)/T}\,dq\) is normalizable with finite second moment and satisfies a Poincar\'e inequality. The joint equilibrium law is
\begin{equation}
 \pi(dq\,dy)=\rho(dq)\,N(hq,T/\kappa)(dy),
 \label{eq:equilibrium}
\end{equation}
so changing \(\nu\) at fixed \(W,T,\kappa,h\) leaves equilibrium unchanged.
Let \(f=q-\mathbb E_\rho q\), \(\sigma_q^2=\operatorname{Var}_\rho q\), and \(A_\nu=-\mathcal L_\nu\), the negative generator of \eqref{eq:sde}. The time of interest is
\begin{equation}
 \tau_q(\nu)=\frac{1}{\sigma_q^2}\int_0^\infty
 \operatorname{Cov}_{\pi}(q(t),q(0))\,dt
 =\frac{\langle f,A_\nu^{-1}f\rangle_\pi}{\sigma_q^2}.
 \label{eq:time}
\end{equation}
The inverse acts on the mean-zero space. Appendix~\ref{app:proof} establishes the spectral gap used in this representation.

\section{Bounds from one scalar Poisson solution}
The equilibrium-reduced diffusion on \(q\) has unit mobility and potential \(W\). Define its centered Poisson solution \(v\) by
\begin{equation}
 \bar A v=f,\qquad \bar A=-(T\partial_{qq}-W'\partial_q),\qquad
 \mathbb E_\rho v=0.
 \label{eq:poisson}
\end{equation}
Its derivative can be computed by quadrature,
\begin{equation}
 v'(q)=\frac{\int_q^\infty f(x)e^{-W(x)/T}\,dx}{T e^{-W(q)/T}}.
 \label{eq:flux}
\end{equation}
The equivalent left-tail formula uses \(-\int_{-\infty}^q\) in the numerator. Write
\begin{equation}
 \bar\tau_q=\frac{T\mathbb E_\rho[(v')^2]}{\sigma_q^2},
 \qquad k_q=\frac{T}{\kappa}\,
 \frac{\mathbb E_\rho[(v'')^2]}{\mathbb E_\rho[(v')^2]} .
 \label{eq:scalar}
\end{equation}
Testing \eqref{eq:poisson} with \(f\) gives \(T\mathbb E_\rho v'=\sigma_q^2\), so
\begin{equation}
 \theta=\frac{\sigma_q^2}{T\bar\tau_q}
       =\frac{(\mathbb E_\rho v')^2}{\mathbb E_\rho[(v')^2]}\in(0,1],
 \qquad d=1-\theta .
 \label{eq:theta}
\end{equation}

\begin{proposition}[Correlation-time bounds and equality]\label{prop:bounds}
Under the assumptions of Section~2, for every \(\nu>0\),
\begin{equation}
 B_-=\bar\tau_q\left(1+\frac{h^2}{\nu+k_q}\right)
 \ \le\ \tau_q(\nu)\ \le\
 B_+=\bar\tau_q\left(1+\frac{h^2}{\nu}\right).
 \label{eq:bounds}
\end{equation}
For \(h\ne0\), \(B_+=\tau_q(\nu)\) at any positive \(\nu\) if and only if \(W\) is quadratic. For \(h=0\) the scalar time is exact. The enlarged trial space yields
\begin{equation}
 B_-\le B_{\rm low}\le\tau_q(\nu),\qquad
 B_{\rm low}=\bar\tau_q\left[1+h^2
 \left(\frac{\theta}{\nu}+\frac{d^2}{k_q+\nu d}\right)\right].
 \tag{8a}\label{eq:combined}
\end{equation}
The second fraction in the brackets is assigned zero when its denominator is zero. The first inequality in \eqref{eq:combined} is strict for nonzero coupling and nonquadratic \(W\).
\end{proposition}

The upper endpoint is the scalar time multiplied by the inverse-mobility quadratic form along the conditional-mean line \(y=hq\), in units of the squared shift in \(q\). A trial function \(v+c(y-hq)v'\) gives \(B_-\), and augmenting these two directions by \(\widetilde y=y-\mathbb E_\pi y\) gives \(B_{\rm low}\). The two directions \(v,\widetilde y\), shown as an intermediate comparison in Figure~\ref{fig:mobility}, give \(\bar\tau_q(1+h^2\theta/\nu)\). For fixed \(W,T,\kappa,h\), all coefficients are determined once. In particular, \(\tau_q(\nu)/\bar\tau_q=1+h^2/\nu+O(\nu^{-2})\) as \(\nu\to\infty\). The difference between the upper endpoint and \(\tau_q(\nu)\), in units of \(\bar\tau_q\), is at most \(h^2k_q/[\nu(\nu+k_q)]\).

For the upper-endpoint estimate the error guarantee is
\begin{equation}
 0\le\frac{B_+-\tau_q(\nu)}{\tau_q(\nu)}
 \le\frac{B_+-B_{\rm low}}{B_{\rm low}}
 =\frac{h^2d k_q}{d\nu^2+(k_q+h^2d)\nu+h^2\theta k_q}.
 \tag{8b}\label{eq:error}
\end{equation}
The right-hand side is assigned zero in the quadratic and uncoupled cases. Otherwise it decreases strictly with \(\nu\) and tends to \(d/\theta\) as \(\nu\downarrow0\). A value at or below a prescribed tolerance certifies that accuracy. A larger value leaves that tolerance undecided.

\section{Evaluation and numerical checks}
For each set of \(W,T,\kappa,h\), compute the equilibrium moments and \(v'\) using one-dimensional quadrature. Compute \(v''=(W'v'-f)/T\) from the flux equation and integrate the two squared derivatives against \(\rho\). Equations~\eqref{eq:bounds}--\eqref{eq:error} give the guarantees from the exact coefficients. The examples evaluate these expressions numerically, with a check at two quadrature tolerances. The examples below are symmetric and have \(\mathbb E_\rho q=0\), so the expectations can be evaluated on the positive half-line. Online Resource~1 specifies the quadrature and discrete solver. Online Resource~2 provides the script and outputs.

\subsection{Quartic potential and barrier range}
Use \(W(q)=q^4/4-\mu q^2/2\), \(T=0.04\), \(\kappa=1+s\), \(h=s/(1+s)\), and \(\mu=s^2/(1+s)-1\). For \(s>s_c=(1+\sqrt 5)/2\) the potential has minima at \(\pm\sqrt\mu\). Its barrier is \(\Delta W=\mu^2/4\). Denote the scaled coupling by \(r=s/s_c\).

For the shallow example \(\mu/\sqrt T=0.25\), Table~\ref{tab:windows} gives the continuous intervals at three mobilities. At \(\nu=0.03\) the added trial direction cuts the error bound from \(72.49\%\) to \(7.15\%\) with the same upper endpoint. At \(\nu=1\) the bound is \(0.534\%\). Figure~\ref{fig:mobility} shows how to use the bound over positive mobilities. For example, the numerically evaluated \(1\%\) tolerance crossing is \(\nu\simeq0.638\) with \(B_{\rm low}\), compared with \(0.799\) using \(B_-\).

\begin{table}[!htbp]
 \centering
 \caption{Evaluated continuous-time bounds for the shallow quartic well at \(T=0.04\) and \(\mu/\sqrt T=0.25\).}
 \label{tab:windows}
 \begin{tabular}{@{}rrrr@{}}
 \toprule
 \(\nu\) & \(B_-\) & \(B_{\rm low}\) & \(B_+\) \\
 \midrule
 0.03 & 33.1716 & 53.3994 & 57.2191 \\
 1 & 5.62066 & 5.62916 & 5.65922 \\
 10 & 4.22366 & 4.22367 & 4.22405 \\
 \bottomrule
 \end{tabular}
\end{table}

Table~\ref{tab:barrier} compares four wells on the same quartic path with \(\nu=0.03\). Along the sampled path the bound grows as \(\theta\) decreases. At the highest barrier considered, \(\Delta W/T=2.0413\), the upper bound on relative error at this mobility is \(95.68\%\). The guarantee thus helps distinguish settings where a one-dimensional calculation can certify a tight tolerance from those where the current trial space leaves it undecided.

\begin{table}[!htbp]
 \centering
 \caption{Precision of the upper-endpoint estimate along the quartic path at \(T=0.04\). The fourth column is the limiting relative width as \(\nu\downarrow0\). The last column is the evaluated bound at \(\nu=0.03\).}
 \label{tab:barrier}
 \begin{tabular}{@{}rrrrr@{}}
 \toprule
 \(r\) & \(\Delta W/T\) & \(\theta\) & Slow limit (\%) & Error bound (\%) \\
 \midrule
 1.036 & 0.01563 & 0.92129 & 8.54 & 7.15 \\
 1.1 & 0.12175 & 0.88170 & 13.42 & 11.03 \\
 1.2 & 0.49557 & 0.77917 & 28.34 & 22.30 \\
 1.4 & 2.04135 & 0.39542 & 152.90 & 95.68 \\
 \bottomrule
 \end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1,horizontal sep=1.9cm},
 width=.43\textwidth,height=5.4cm,xmode=log,xmin=.01,xmax=10,
 xlabel={Hidden mobility \(\nu\)},tick label style={font=\small},
 legend style={font=\scriptsize,cells={anchor=west}},grid=major,grid style={gray!22}]
\nextgroupplot[title={(a) Integral-time bounds},ymode=log,ylabel={Integral time},legend pos=north east]
\addplot[black,thick] coordinates {(0.01,163.5281677) (0.01091376715,150.1769042) (0.01191103133,137.9434898) (0.01299942224,126.7343316) (0.01418726674,116.4636724) (0.01548365257,107.0529355) (0.01689849787,98.4301228) (0.01844262709,90.52926461) (0.02012785376,83.28991445) (0.02196707091,76.65668684) (0.02397434968,70.5788335) (0.02616504699,65.00985511) (0.02855592302,59.90714555) (0.03,57.21911376) (0.03116526945,55.23166596) (0.03401304938,50.94764603) (0.03712105009,47.02231038) (0.04051304969,43.42562777) (0.04421499907,40.13008137) (0.04825522043,37.1104582) (0.05266462393,34.34365631) (0.05747694425,31.80850794) (0.06272899858,29.48561766) (0.06846096839,27.35721392) (0.07471670676,25.40701312) (0.08154407395,23.62009502) (0.08899530353,21.98278861) (0.09712740198,20.48256747) (0.0999228702,20.02325377) (0.1060025849,19.107954) (0.1156887528,17.84843155) (0.126260011,16.694364) (0.137797236,15.63692203) (0.1503886947,14.66801555) (0.1641307195,13.78023182) (0.1791284455,12.96677877) (0.1954966143,12.22143296) (0.2133604527,11.53849205) (0.2328566298,10.91273112) (0.2541343037,10.33936272) (0.2773562614,9.814000207) (0.2792690345,9.774621251) (0.3027001654,9.332624251) (0.330359912,8.891552027) (0.3605471154,8.487409059) (0.3934927263,8.117103405) (0.4294487989,7.777801999) (0.4686904192,7.466908976) (0.5115178099,7.182045813) (0.5582586269,6.921033131) (0.6092704661,6.681874023) (0.6381518795,6.563421102) (0.6649435997,6.462738774) (0.7257039612,6.261950864) (0.792016405,6.077974143) (0.7993539044,6.059492682) (0.8643882621,5.909401075) (0.9433732216,5.754941973) (1,5.659222605) (1.029575567,5.613415128) (1.1236548,5.483737774) (1.226330684,5.364917799) (1.338388753,5.256046157) (1.46068632,5.156289913) (1.594159037,5.06488587) (1.739828053,4.981134731) (1.898807824,4.904395748) (2.072314645,4.83408182) (2.261675949,4.769655004) (2.468340467,4.710622393) (2.69388931,4.656532353) (2.940048064,4.606971061) (3.208699997,4.561559342) (3.501900461,4.51994977) (3.821892621,4.481824004) (4.171124612,4.446890361) (4.552268276,4.414881575) (4.968239595,4.385552759) (5.422221007,4.358679531) (5.917685748,4.334056294) (6.45842443,4.311494664) (7.048574036,4.290822031) (7.692649575,4.271880238) (8.39557862,4.254524367) (9.162739012,4.238621635) (10,4.224050377)}; \addlegendentry{\(B_+\)}
\addplot[orange!80!black,dashdotted,thick] coordinates {(0.01,49.90690658) (0.01091376715,48.73350664) (0.01191103133,47.51957617) (0.01299942224,46.26785073) (0.01418726674,44.98153565) (0.01548365257,43.6642866) (0.01689849787,42.32017831) (0.01844262709,40.953662) (0.02012785376,39.56951193) (0.02196707091,38.17276223) (0.02397434968,36.76863587) (0.02616504699,35.36246752) (0.02855592302,33.95962293) (0.03,33.17162349) (0.03116526945,32.56541732) (0.03401304938,31.18503529) (0.03712105009,29.82345504) (0.04051304969,28.48537897) (0.04421499907,27.17517272) (0.04825522043,25.89681425) (0.05266462393,24.65385393) (0.05747694425,23.44938608) (0.06272899858,22.28603223) (0.06846096839,21.1659354) (0.07471670676,20.09076479) (0.08154407395,19.06172957) (0.08899530353,18.07960067) (0.09712740198,17.14473882) (0.0999228702,16.85153294) (0.1060025849,16.25712755) (0.1156887528,15.41640963) (0.126260011,14.6219255) (0.137797236,13.87275253) (0.1503886947,13.167744) (0.1641307195,12.50556693) (0.1791284455,11.88473802) (0.1954966143,11.30365721) (0.2133604527,10.76063842) (0.2328566298,10.25393734) (0.2541343037,9.781776146) (0.2773562614,9.342365037) (0.2792690345,9.309163096) (0.3027001654,8.933920858) (0.330359912,8.554682826) (0.3605471154,8.202925589) (0.3934927263,7.876969855) (0.4294487989,7.575190789) (0.4686904192,7.296024455) (0.5115178099,7.037972511) (0.5582586269,6.799605405) (0.6092704661,6.57956428) (0.6381518795,6.469997169) (0.6649435997,6.37656178) (0.7257039612,6.189381956) (0.792016405,6.016879413) (0.7993539044,5.999497705) (0.8643882621,5.857977868) (0.9433732216,5.711668221) (1,5.620655088) (1.029575567,5.57700627) (1.1236548,5.453110151) (1.226330684,5.33915759) (1.338388753,5.234383039) (1.46068632,5.138074743) (1.594159037,5.049571787) (1.739828053,4.968261171) (1.898807824,4.893574924) (2.072314645,4.824987302) (2.261675949,4.762012066) (2.468340467,4.704199876) (2.69388931,4.651135786) (2.940048064,4.60243687) (3.208699997,4.55774996) (3.501900461,4.516749519) (3.821892621,4.479135627) (4.171124612,4.444632094) (4.552268276,4.412984691) (4.968239595,4.383959493) (5.422221007,4.357341336) (5.917685748,4.332932373) (6.45842443,4.310550738) (7.048574036,4.290029297) (7.692649575,4.271214496) (8.39557862,4.253965288) (9.162739012,4.23815214) (10,4.22365612)}; \addlegendentry{\(B_-\)}
\addplot[green!55!black,dashed] coordinates {(0.01,150.9775063) (0.01091376715,138.6770607) (0.01191103133,127.4064834) (0.01299942224,117.0795476) (0.01418726674,107.6172458) (0.01548365257,98.94718563) (0.01689849787,91.00303578) (0.01844262709,83.72401861) (0.02012785376,77.05444515) (0.02196707091,70.94328906) (0.02397434968,65.34379623) (0.02616504699,60.21312708) (0.02855592302,55.51202885) (0.03,53.03555996) (0.03116526945,51.20453523) (0.03401304938,47.25769125) (0.03712105009,43.64130112) (0.04051304969,40.32769723) (0.04421499907,37.29152846) (0.04825522043,34.50956626) (0.05266462393,31.9605269) (0.05747694425,29.62490866) (0.06272899858,27.48484263) (0.06846096839,25.52395597) (0.07471670676,23.72724671) (0.08154407395,22.0809689) (0.08899530353,20.57252751) (0.09712740198,19.19038204) (0.0999228702,18.76721886) (0.1060025849,17.92395821) (0.1156887528,16.76356711) (0.126260011,15.70033103) (0.137797236,14.72611556) (0.1503886947,13.83346735) (0.1641307195,13.01555709) (0.1791284455,12.26612727) (0.1954966143,11.57944428) (0.2133604527,10.95025458) (0.2328566298,10.37374448) (0.2541343037,9.845503318) (0.2773562614,9.36148973) (0.2792690345,9.325210114) (0.3027001654,8.918000711) (0.330359912,8.511643298) (0.3605471154,8.139308606) (0.3934927263,7.798148045) (0.4294487989,7.485551527) (0.4686904192,7.199127496) (0.5115178099,6.936684631) (0.5582586269,6.696215084) (0.6092704661,6.475879114) (0.6381518795,6.36674909) (0.6649435997,6.273991015) (0.7257039612,6.089006219) (0.792016405,5.919509479) (0.7993539044,5.90248261) (0.8643882621,5.764204039) (0.9433732216,5.621901717) (1,5.533715991) (1.029575567,5.491513814) (1.1236548,5.372042782) (1.226330684,5.262574593) (1.338388753,5.162271748) (1.46068632,5.070366869) (1.594159037,4.986156827) (1.739828053,4.908997364) (1.898807824,4.838298161) (2.072314645,4.773518327) (2.261675949,4.714162256) (2.468340467,4.659775836) (2.69388931,4.60994298) (2.940048064,4.564282434) (3.208699997,4.522444868) (3.501900461,4.484110198) (3.821892621,4.44898514) (4.171124612,4.416800966) (4.552268276,4.387311448) (4.968239595,4.360290972) (5.422221007,4.335532814) (5.917685748,4.312847561) (6.45842443,4.292061656) (7.048574036,4.273016073) (7.692649575,4.255565103) (8.39557862,4.239575234) (9.162739012,4.224924135) (10,4.211499715)}; \addlegendentry{Trial \(v,\tilde y\)}
\addplot[blue!70!black,thick] coordinates {(0.01,151.3637862) (0.01091376715,139.0622573) (0.01191103133,127.7905046) (0.01299942224,117.4622941) (0.01418726674,107.9986109) (0.01548365257,99.32705434) (0.01689849787,91.38128472) (0.01844262709,84.10051546) (0.02012785376,77.42904824) (0.02196707091,71.31584697) (0.02397434968,65.71414741) (0.02616504699,60.58109954) (0.02855592302,55.87743985) (0.03,53.39944105) (0.03116526945,51.5671911) (0.03401304938,47.61738727) (0.03712105009,43.99782148) (0.04051304969,40.68081512) (0.04421499907,37.64100634) (0.04825522043,34.8551562) (0.05266462393,32.30197117) (0.05747694425,29.9619405) (0.06272899858,27.81718717) (0.06846096839,25.85133148) (0.07471670676,24.04936598) (0.08154407395,22.39754095) (0.08899530353,20.88325947) (0.09712740198,19.4949813) (0.0999228702,19.0697655) (0.1060025849,18.22213484) (0.1156887528,17.05503638) (0.126260011,15.98481617) (0.137797236,15.00335062) (0.1503886947,14.10320016) (0.1641307195,13.27755222) (0.1791284455,12.52016892) (0.1954966143,11.82533912) (0.2133604527,11.18783433) (0.2328566298,10.60286827) (0.2541343037,10.06605975) (0.2773562614,9.573398456) (0.2792690345,9.536436668) (0.3027001654,9.121213685) (0.330359912,8.706145482) (0.3605471154,8.325118206) (0.3934927263,7.975316231) (0.4294487989,7.654161658) (0.4686904192,7.359293878) (0.5115178099,7.088550833) (0.5582586269,6.839951881) (0.6092704661,6.611682103) (0.6381518795,6.498436734) (0.6649435997,6.402077985) (0.7257039612,6.209614332) (0.792016405,6.032892349) (0.7993539044,6.015118848) (0.8643882621,5.87062877) (0.9433732216,5.721645961) (1,5.629164738) (1.029575567,5.584862912) (1.1236548,5.459287042) (1.226330684,5.344006733) (1.338388753,5.238184546) (1.46068632,5.141051032) (1.594159037,5.051899104) (1.739828053,4.970078896) (1.898807824,4.894993081) (2.072314645,4.826092582) (2.261675949,4.762872667) (2.468340467,4.704869358) (2.69388931,4.651656154) (2.940048064,4.602841018) (3.208699997,4.558063616) (3.501900461,4.516992779) (3.821892621,4.479324171) (4.171124612,4.444778143) (4.552268276,4.413097761) (4.968239595,4.384046988) (5.422221007,4.357409008) (5.917685748,4.332984692) (6.45842443,4.31059117) (7.048574036,4.290060532) (7.692649575,4.271238617) (8.39557862,4.253983909) (9.162739012,4.238166512) (10,4.223667209)}; \addlegendentry{\(B_{\rm low}\)}
\nextgroupplot[title={(b) Error bounds},ymode=log,ylabel={Error bound (\%)},legend pos=north east]
\addplot[orange!80!black,dashdotted,thick] coordinates {(0.01,227.6664071) (0.01091376715,208.1594462) (0.01191103133,190.2877108) (0.01299942224,173.9144559) (0.01418726674,158.9143984) (0.01548365257,145.1727574) (0.01689849787,132.5843764) (0.01844262709,121.0529173) (0.02012785376,110.4901233) (0.02196707091,100.8151424) (0.02397434968,91.95390807) (0.02616504699,83.83857142) (0.02855592302,76.40698092) (0.03,72.49416138) (0.03116526945,69.60220537) (0.03401304938,63.37209677) (0.03712105009,57.66888951) (0.04051304969,52.44883285) (0.04421499907,47.67185395) (0.04825522043,43.30124872) (0.05266462393,39.3033982) (0.05747694425,35.64750836) (0.06272899858,32.30537116) (0.06846096839,29.25114527) (0.07471670676,26.46115459) (0.08154407395,23.91370327) (0.08899530353,21.58890566) (0.09712740198,19.46853019) (0.0999228702,18.82155673) (0.1060025849,17.53585582) (0.1156887528,15.77554032) (0.126260011,14.17349923) (0.137797236,12.71679497) (0.1503886947,11.39353517) (0.1641307195,10.19277972) (0.1791284455,9.104455984) (0.1954966143,8.119281533) (0.2133604527,7.228694145) (0.2328566298,6.424788456) (0.2541343037,5.700258935) (0.2773562614,5.048348759) (0.2792690345,5) (0.3027001654,4.462804171) (0.330359912,3.937833908) (0.3605471154,3.468073267) (0.3934927263,3.048552354) (0.4294487989,2.674668073) (0.4686904192,2.342159376) (0.5115178099,2.04708532) (0.5582586269,1.785805479) (0.6092704661,1.554962284) (0.6381518795,1.443956317) (0.6649435997,1.351464891) (0.7257039612,1.172474238) (0.792016405,1.015388981) (0.7993539044,1) (0.8643882621,0.8778320541) (0.9433732216,0.7576376913) (1,0.6861747562) (1.029575567,0.652838742) (1.1236548,0.5616542199) (1.226330684,0.4824770356) (1.338388753,0.4138619148) (1.46068632,0.3545135278) (1.594159037,0.3032748773) (1.739828053,0.2591160052) (1.898807824,0.2211230802) (2.072314645,0.1884879301) (2.261675949,0.1604980748) (2.468340467,0.1365273077) (2.69388931,0.1160268616) (2.940048064,0.09851718211) (3.208699997,0.08358032196) (3.501900461,0.07085295547) (3.821892621,0.06002000401) (4.171124612,0.05080885413) (4.552268276,0.04298414303) (4.968239595,0.03634308094) (5.422221007,0.03071127601) (5.917685748,0.02593902526) (6.45842443,0.02189803376) (7.048574036,0.0184785245) (7.692649575,0.01558670194) (8.39557862,0.01314253367) (9.162739012,0.01107781668) (10,0.00933449661)}; \addlegendentry{Using \(B_-\)}
\addplot[blue!70!black,thick] coordinates {(0.01,8.03652037) (0.01091376715,7.992569028) (0.01191103133,7.945023218) (0.01299942224,7.893628773) (0.01418726674,7.838120749) (0.01548365257,7.778224343) (0.01689849787,7.71365614) (0.01844262709,7.644125736) (0.02012785376,7.569337785) (0.02196707091,7.488994514) (0.02397434968,7.402798756) (0.02616504699,7.310457554) (0.02855592302,7.211686349) (0.03,7.153020027) (0.03116526945,7.106213804) (0.03401304938,6.993787252) (0.03712105009,6.874178775) (0.04051304969,6.747191873) (0.04421499907,6.612668658) (0.04825522043,6.470497485) (0.05266462393,6.320620877) (0.05747694425,6.163043559) (0.06272899858,5.99784039) (0.06846096839,5.825163919) (0.07471670676,5.645251253) (0.08154407395,5.458429904) (0.08899530353,5.265122252) (0.09712740198,5.065848244) (0.0999228702,5) (0.1060025849,4.861225998) (0.1156887528,4.651969967) (0.126260011,4.438886423) (0.137797236,4.222866095) (0.1503886947,4.004873892) (0.1641307195,3.7859358) (0.1791284455,3.567123167) (0.1954966143,3.349534757) (0.2133604527,3.134277078) (0.2328566298,2.922443635) (0.2541343037,2.715093843) (0.2773562614,2.513232392) (0.2792690345,2.497626642) (0.3027001654,2.317789868) (0.330359912,2.129605398) (0.3605471154,1.94941199) (0.3934927263,1.777825104) (0.4294487989,1.615334846) (0.4686904192,1.462301955) (0.5115178099,1.318957592) (0.5582586269,1.185406734) (0.6092704661,1.061634825) (0.6381518795,1) (0.6649435997,0.9475171897) (0.7257039612,0.842830645) (0.792016405,0.747266673) (0.7993539044,0.7377050248) (0.8643882621,0.6604455252) (0.9433732216,0.5819306516) (1,0.5339667242) (1.029575567,0.5112429101) (1.1236548,0.4478740913) (1.226330684,0.3912993943) (1.338388753,0.3409885848) (1.46068632,0.2964156695) (1.594159037,0.2570670073) (1.739828053,0.2224478593) (1.898807824,0.1920874388) (2.072314645,0.1655425738) (2.261675949,0.1424001239) (2.468340467,0.1222783142) (2.69388931,0.1048271565) (2.940048064,0.0897281238) (3.208699997,0.07669323738) (3.501900461,0.06546371127) (3.821892621,0.05580828094) (4.171124612,0.04752132654) (4.552268276,0.04042088203) (4.968239595,0.03434660408) (5.422221007,0.02915775898) (5.917685748,0.02473127148) (6.45842443,0.0209598672) (7.048574036,0.01775033007) (7.692649575,0.01502188772) (8.39557862,0.01270473131) (9.162739012,0.0107386708) (10,0.009071922921)}; \addlegendentry{Using \(B_{\rm low}\)}
\addplot[gray,densely dashed] coordinates {(.01,1) (10,1)};
\addplot[gray,dotted] coordinates {(.01,5) (10,5)};
\end{groupplot}
\end{tikzpicture}
\caption{Continuous bounds at the shallow quartic parameters of Table~\ref{tab:windows}. Panel (a) compares the three lower endpoints with the common upper endpoint. The two-direction trial uses the scalar solution \(v\) and the centered hidden coordinate \(\tilde y\). Panel (b) uses the upper endpoint as the estimate. The gray guides mark the \(1\%\) and \(5\%\) tolerances.}
\label{fig:mobility}
\end{figure}

\subsection{Nonpolynomial potential and two-dimensional comparison}
Set \(T=\kappa=h=1\) and \(W(q)=q^2/2+q^4/4-\log(1+q^2)\). This potential has \(W''\ge-1\) and satisfies the marginal Poincar\'e assumption (Appendix~\ref{app:proof}). The exact scalar solution is \(v(q)=\arctan q\), as substitution in \eqref{eq:poisson} verifies. At \(\nu=0.1\) the strengthened interval is \([7.58107,8.29800]\), with error bound \(9.46\%\) compared with \(305.8\%\) from \(B_-\).

We also solve a two-dimensional discrete Poisson equation for a nearest-neighbor reversible discretization on rectangles with reflecting boundaries. For adjacent nodes \(i,j\) in direction \(\ell\), use rate \(m_\ell T(\Delta_\ell)^{-2}\exp[-(V_j-V_i)/(2T)]\), where \(m_q=1\), \(m_y=\nu\). The Gibbs weights are stationary by detailed balance. The discrete covariance integral is evaluated by solving the centered Poisson equation in these weights. Table~\ref{tab:grid} shows the sensitivity to grid size and domain. The calculated times lie inside the continuous interval and give a numerical comparison at this example. The linear residual checks the algebraic solve on each grid. A quadratic control with \(W(q)=q^2/2\) has full-line time \(11\) and gives \(11.01051\) on the control grid described in Online Resource~1.

\begin{table}[!htbp]
 \centering
 \caption{Two-dimensional numerical comparison at \(\nu=0.1\) for the nonpolynomial example. The reflecting box is \([-L_q,L_q]\times[-L_y,L_y]\) and each axis has \(n\) nodes.}
 \label{tab:grid}
 \begin{tabular}{@{}rrrr@{}}
 \toprule
 \(n\) & \(L_q\) & \(L_y\) & Discrete time \\
 \midrule
 121 & 3.6 & 4.6 & 7.63864 \\
 181 & 3.6 & 4.6 & 7.63466 \\
 181 & 4.5 & 5.8 & 7.65048 \\
 241 & 4.5 & 5.8 & 7.64860 \\
 \bottomrule
 \end{tabular}
\end{table}

\section{Conclusion}
One scalar Poisson solution produces both endpoints of an interval for the full integrated correlation time at every positive hidden mobility. At nonzero coupling the friction-corrected scalar time equals the full time precisely for quadratic potentials, and a hidden-coordinate trial direction tightens the lower endpoint for nonquadratic potentials. The interval width divided by the lower endpoint bounds the relative overestimate from the upper endpoint. The quartic examples show where the evaluated bound is small and where it leaves tighter tolerances undecided. The nonpolynomial example illustrates the same computation outside polynomial models.

\appendix
\section{Proof of Proposition~\ref{prop:bounds}}\label{app:proof}
\paragraph{Reversible form and spectral gap.}
Write \(x=(q,y)\) and \(|x|^2=q^2+y^2\). Since \(W''\ge-M\) for some \(M\ge0\), the Hessian of \(V\) is bounded below by \(-M I\). Integrating its Hessian along a ray gives \(x\cdot\nabla V(x)\ge x\cdot\nabla V(0)-M|x|^2\). For each \(\nu>0\), \(F=1+q^2+y^2/\nu\) satisfies \(\mathcal L_\nu F=4T-2x\cdot\nabla V(x)\le C_\nu F\). Localization with the stopped diffusion gives nonexplosion.

Integration by parts against \(\pi\) gives the symmetric form
\[
 \mathcal E_\nu(u)=T\mathbb E_\pi[u_q^2+\nu u_y^2].
\]
Smooth compactly supported functions are a core in the weighted \(H^1(\pi)\) norm. Indeed, first cut off at large radii with uniformly bounded cutoff gradients, then mollify on compact sets where the density is bounded above and bounded away from zero. On bounded regions with killing at the boundary, integration by parts identifies the stopped diffusion semigroup with the corresponding Dirichlet realization. Exhausting the regions by balls gives the form closure because their compactly supported test spaces exhaust the core. Nonexplosion gives the full diffusion semigroup in the same limit. Thus the associated nonnegative self-adjoint operator is \(A_\nu\).

In coordinates \(z=y-hq\), set \(U(q,z)=u(q,z+hq)\). The measure is a product and the gradient energy is
\[
 u_q^2+\nu u_y^2=(U_q-hU_z)^2+\nu U_z^2.
\]
The quadratic form on the right is positive definite for \(\nu>0\). The marginal Poincar\'e inequality and the Gaussian one then give a gap on the centered space. This proves the inverse representation in \eqref{eq:time}. The scalar form \(T\mathbb E_\rho[(v')^2]\) also has a gap by assumption.

For the examples, the quartic and nonpolynomial marginals satisfy the one-dimensional Poincar\'e condition directly. Choose \(R_0\) so that \(W'(q)\ge c q>0\) for \(q\ge R_0\), for some \(c>0\), and use evenness. Then \(\int_t^\infty x e^{-W(x)/T}dx\le(T/c)e^{-W(t)/T}\) for \(t\ge R_0\); the ratio is bounded also on \([0,R_0]\). On the positive half-line apply \((g(x)-g(0))^2\le x\int_0^x |g'(t)|^2dt\), integrate in \(\rho\), and repeat on the negative half-line. This bounds \(\operatorname{Var}_\rho g\) by a finite multiple of \(\mathbb E_\rho[|g'|^2]\). The nonpolynomial curvature bound follows from \(W''+1=q^2(3q^4+8q^2+9)/(1+q^2)^2\).

\paragraph{Scalar regularity and the flux formula.}
Put \(w=v'\). The scalar flux equation yields local regularity, and differentiating it gives \(-Tw''+W'w'+W''w=f'\) weakly. Test with \(\chi_R^2 w\), where \(0\le\chi_R\le1\), \(\chi_R=1\) on \([-R,R]\), \(\chi_R=0\) outside \([-2R,2R]\), and \(|\chi_R'|\le C/R\). Since \(W''\ge-M\) with \(M\ge0\), Young's inequality gives
\[
 \frac{T}{2}\int \chi_R^2(w')^2\,d\rho
 \le\|f'\|_\rho\|w\|_\rho+M\|w\|_\rho^2
          +2T\int(\chi_R')^2w^2\,d\rho .
\]
The scalar form solution has \(w\in L^2(\rho)\), so Fatou's lemma gives \(v''\in L^2(\rho)\). The derivative of \(e^{-W/T}v'\) is \(-e^{-W/T}f/T\) and is integrable. Its limits at both infinite tails are zero: a nonzero limit would force infinite weighted energy since \(\int e^{W/T}dq\) diverges in either infinite tail by Cauchy--Schwarz and integrability of \(e^{-W/T}\). Integrating from the right gives \eqref{eq:flux}.

\paragraph{Upper bound, equality and the basic lower bound.}
Let \(P\) be conditional expectation over \(y\) at fixed \(q\), and put \(D=T\mathbb E_\rho[(v')^2]\). Differentiation of the translated Gaussian gives \((Pu)'=P(u_q+hu_y)\). This identity extends by closure, since Jensen's inequality controls the scalar form norm by the joint form norm. Testing the scalar weak equation with \(Pu\) and completing squares gives
\[
 2\langle f,u\rangle_\pi-\mathcal E_\nu(u)
 =D(1+h^2/\nu)-T\|u_q-v'\|_\pi^2
             -T\nu\|u_y-(h/\nu)v'\|_\pi^2.
\]
The supremum over centered \(u\) is \(\langle f,A_\nu^{-1}f\rangle_\pi\), giving \(B_+\). The gap ensures attainment. For \(h\ne0\), equality forces both squares to vanish. Commuting the mixed weak derivatives gives \(v''=0\). Then \(v'\) is constant and positive by \(T\mathbb E_\rho v'=\sigma_q^2\). The scalar equation forces \(W'=(q-\mathbb E_\rho q)/v'\), so \(W\) is quadratic. Conversely, when \(v'\) is constant a centered linear \(u\) realizes both gradients. If \(h=0\), \(u=v(q)\) realizes them for any admissible \(W\).

For the basic lower bound take \(u_c=v+c z v'\). This lies in the joint form domain by scalar regularity and Gaussian second moments. Its pairing with \(f\) is \(D\) and its energy is \(D[(1-ch)^2+c^2(\nu+k_q)]\). Minimizing at \(c=h/(\nu+k_q+h^2)\) and optimizing the overall trial scale gives \(B_-\).

\paragraph{Adding the centered hidden coordinate.}
Write \(J_2=\mathbb E_\rho[(v')^2]\), \(J_1=\mathbb E_\rho v'\), and \(\widetilde y=y-\mathbb E_\pi y\). Replace \(zv'\) by \(\psi=zv'-J_1\widetilde y\). The direction \(\widetilde y\) is form-orthogonal to \(v,\psi\), has energy \(T\nu\), and has pairing \(hTJ_1\) with \(f\). Its contribution to the variational maximum, divided by \(D=TJ_2\), is \(h^2\theta/\nu\). For \(v,\psi\), the normalized energy matrix and source vector are
\[
 \begin{pmatrix}1&-h\\-h& h^2+k_q+\nu d\end{pmatrix},
 \qquad (1,-h\theta)^{\mathsf T}.
\]
Optimizing their coefficients gives \(1+h^2d^2/(k_q+\nu d)\). If \(k_q+\nu d=0\), \(\psi\) is redundant and the added term is zero. Dividing the combined variational value by \(\sigma_q^2\) gives \eqref{eq:combined}. For \(k_q+\nu d>0\),
\[
 \frac{B_{\rm low}-B_-}{\bar\tau_q}
   =\frac{h^2\theta k_q^2}{\nu(k_q+\nu d)(k_q+\nu)} .
\]
For nonquadratic \(W\), \(v'\) is nonconstant, so \(d,k_q>0\), and the increase is strict when \(h\ne0\). Subtraction gives \eqref{eq:error}; its denominator is strictly increasing in \(\nu\) in this case. Evaluating the slow limit gives \(d/\theta\).

\section*{Statements and Declarations}
\subsection*{Funding}
No funding was received.
\subsection*{Competing interests}
The author declares no competing interests.
\subsection*{Data and code availability}
Online Resource~1 gives the numerical methods and reproduction instructions. Online Resource~2 contains the calculation script, saved outputs and figure data for the present manuscript.
\subsection*{AI-use disclosure}
OpenAI ChatGPT/Codex assisted with literature research, reasoning, code development, calculation checks and drafting. Consensus and PaperQA with DeepSeek assisted with literature retrieval and citation checking during preparation. OpenAI's public mathematical manuscript collection was consulted for method selection (\url{https://github.com/openai/math/tree/adc7f1241b42e322a6451854ab7e4b4c146bf78a}). The author reviewed the assisted work and takes responsibility for the manuscript.

\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\section{Scalar quadrature}
All examples in the article use even potentials. For each function \(g\) needed in the scalar calculation, compute \(\mathbb E_\rho g\) as the ratio of integrals of \(g(q)e^{-W(q)/T}\) and \(e^{-W(q)/T}\) on \([0,\infty)\). The integrated functions here are \(q^2,(v')^2,(v'')^2\). The examples give the following explicit derivatives of the scalar solution:
\[
 \begin{aligned}
 v'_{\rm quartic}(q)
  &= \frac{\sqrt{\pi}}{2\sqrt{T}}\operatorname{erfcx}
         \!\left(\frac{q^2-\mu}{2\sqrt{T}}\right),\\
 v'_{\rm nonpolynomial}(q)&=(1+q^2)^{-1}.
 \end{aligned}
\]
Here \(\operatorname{erfcx}(u)=e^{u^2}\operatorname{erfc}(u)\). The quartic formula follows by substituting \((x^2-\mu)/(2\sqrt T)\) in the positive-tail flux integral. Use \(v''=(W'v'-q)/T\) for the quartic example and \(v''=-2q/(1+q^2)^2\) for the nonpolynomial example with \(T=1\). The script repeats the quadrature using absolute and relative tolerances \(5\times10^{-11}\) and \(5\times10^{-13}\), then compares the scalar coefficients and evaluated bounds. Tolerance crossings are obtained by one-dimensional root finding.

\section{Two-dimensional discrete Poisson control}
Use \(n\) uniformly spaced nodes on each axis of the indicated rectangle. At an outer boundary the outward edges are omitted. For an edge from \(i\) to \(j\) in direction \(\ell\), set
\[
 Q_{ij}=\frac{m_\ell T}{\Delta_\ell^2}\exp[-(V_j-V_i)/(2T)],\qquad
 Q_{ii}=-\sum_{j\ne i}Q_{ij}.
\]
Here \(m_q=1\), \(m_y=\nu\), \(\Delta_\ell\) is the corresponding spacing, and \(\pi_i\propto e^{-V_i/T}\). This choice satisfies \(\pi_iQ_{ij}=\pi_jQ_{ji}\). Center the grid observable \(f\) in \(\pi\) and set \(b_i=\sqrt{\pi_i}f_i\). Solve the symmetric system \(Kx=b\) with \(K=\operatorname{diag}(\sqrt\pi)(-Q)\operatorname{diag}(\sqrt\pi)^{-1}\). Pinning the central node to zero removes the constant mode of the original Poisson equation. The time equals \(b^{\mathsf T}x/(b^{\mathsf T}b)\). The recorded residual is \(\|Kx-b\|_2/\|b\|_2\) on the full system. Grid refinement and enlargement of the rectangle provide numerical comparisons of this time.

For the quadratic control use \(W(q)=q^2/2\), \(T=\kappa=h=1\), \(\nu=0.1\), a \(181\)-by-\(181\) grid and half-widths \(L_q=5,\ L_y=8\). Proposition~1 of the main text gives the exact full-line time \(11\).

\section{Reproduction}
Extract Online Resource~2 and run
\begin{quote}
 \verb|python verify_bounds.py --output reproduced|
\end{quote}
with Python, NumPy and SciPy as specified in \texttt{requirements.txt}. The saved \texttt{results.json} includes the scalar coefficients, tabulated intervals, quartic barrier path, numerical controls, algebraic residuals and tolerance crossings. The saved \texttt{mobility\_figure.csv} contains the plotted coordinates. The checks compare quadratures at the two tolerances and check all discrete controls, including comparison to the exact harmonic time.

\clearpage
\endgroup

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25445168}.
\end{document}